\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{navy}{HTML}{1D354A}
\definecolor{link}{HTML}{125D66}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,pdfauthor={Niqi Ao},
pdftitle={A support threshold for one-point spectral gap comparison in permutation walks}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\red}{\gamma_{\mathrm{red}}}
\newcommand{\pa}{\gamma_{A_n}}
\newcommand{\g}{\gamma_1}
\newcommand{\HH}{\mathcal H}
\newcommand{\NN}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{navy} A support threshold for one-point spectral gap\\[3pt]
comparison in permutation walks\par}
\vspace{11pt}
{\large Niqi Ao\par}
{\small University of Melbourne \quad
\href{https://orcid.org/0009-0009-5884-4920}{ORCID 0009-0009-5884-4920}\par}
{\small 4 January 2027\par}
\end{center}

\begin{abstract}
Consider a random walk on the alternating group that chooses a triple with an arbitrary probability law and applies one of its two $3$-cycles with equal probability. If the triples connect the points, we prove that the gap of the walk is at least $1/600$ of the one-point gap and at most the one-point gap. The proof uses a matching of transpositions chosen separately for each test vector. It also applies to mixtures of transpositions and $3$-cycles after the sign representation is removed. On five points the ratio can equal $3-\sqrt5$. On $2m$ points we construct a uniform generating set of double transpositions for which the ratio is $O(m^{-2})$. Thus three is the largest bound on the number of moved points per step that guarantees a uniform one-point comparison for symmetric generating walks on alternating groups.
\end{abstract}

\section{The comparison problem}
How well can one estimate the spectral gap of a permutation walk by tracking a single point? This question was motivated in part by the effect of support placement on Cayley diameter. For every sufficiently large prime $p$, one can fix a cyclic shift on $p$ points and choose two partial reflections of the same cycle type so that the ratio of the resulting diameters is at least $c p/(\log p)^3$ for an absolute $c>0$ \cite[Corollary~3]{Ao}. Here we ask how the overlaps among the supports of many small permutations affect the gap. The one-point chain records the total rate of motion between each pair of points. Our proof uses this information directly and is independent of the diameter bound.

Let $n\ge3$ and write $[n]=\{1,\ldots,n\}$. Assign probabilities $p_T$ to the three-element subsets $T$ of $[n]$. Given $T$, choose uniformly between its two $3$-cycles. Join two points if some triple of positive weight contains both. Throughout, the gap of a symmetric walk is the least eigenvalue of $I-P$ on the orthogonal complement of the constants, where $P$ is its transition operator. This convention allows a zero gap for a disconnected walk.

\begin{theorem}[Weighted $3$-cycles]\label{th:pure}
If the graph just defined is connected, the right random walk on $A_n$ and its action on $[n]$ have respective gaps $\pa$ and $\g$ satisfying
\begin{equation}\label{eq:pure}
                 \frac{1}{600}\g\ \le\ \pa\ \le\ \g .
\end{equation}
The bounds are uniform in the number of points, the incidence degrees and the positive weights.
\end{theorem}

\noindent
The two ends of the comparison have different origins. A function of a single point lifts to a function on the group. The lower bound must also control functions of many points. On a given triple both $3$-cycles act trivially in the sign representation of $S_3$. A comparison with the sum of the three transposition Laplacians on that triple therefore fails on this representation.

\paragraph{Context.}
For weighted transpositions the one-point and group gaps coincide by the theorem of Caputo, Liggett and Richthammer \cite[Theorem~1.1]{CLR}. Huang and Huang determined the second eigenvalues for the full set of $3$-cycles and for all $3$-cycles moving one or two prescribed points \cite[Theorems~2.3, 3.2 and 3.4]{HH}. Li, Xia and Zhou discuss these cases and treat longer cycles subject to prescribed-point constraints \cite[Theorems~1.2 and 1.3]{LXZ}. Our comparison permits arbitrary deletions and changes of weight that preserve connectivity. It does not recover the exact eigenvalue formulas in these special families. In the hypergraph shuffle studied by Alon, Kozma and Puder \cite[Section~1.1]{AKP}, a selected triple is updated by a uniform element of $S_3$, so its local sign component behaves differently.

For conjugacy-invariant weights Parzanchevski and Puder obtained an asymptotically sharp one-point comparison after discarding the trivial and sign representations \cite[Theorem~1.10]{PP}. The Kozma--Puder conjecture \cite[Conjecture~1.11]{PP} asks for a constant comparison using actions on a bounded number of points and their sign twists. The next theorem treats arbitrary symmetric weights on permutations moving at most three points. Section~\ref{sec:four} gives a four-point obstruction that is visible on pairs.

\section{The reduced gap and the one-point graph}\label{sec:red}
Let $\mu$ be a symmetric probability measure on $S_n$ with
$|\supp(g)|\le3$ whenever $\mu(g)>0$, where $\supp(g)=\{x:g(x)\ne x\}$. Allow a holding probability at the identity. For the pair $e=\{x,y\}$ write $q_e=\mu((x\,y))$. Write $p_T$ for the total mass of the two cycles on $T$ and $q=\sum_e q_e$. Define conductances
\begin{equation}\label{eq:c}
                 c_e=q_e+\frac12\sum_{T\supset e}p_T .
\end{equation}
Each of the two orientations of a triple has mass $p_T/2$. Thus the one-point Laplacian is
\[
     (L_1 h)(x)=\sum_{y\ne x}c_{\{x,y\}}(h(x)-h(y)).
\]
We assume that the edges with $c_e>0$ form a connected graph. All edge sums below are over unordered positive edges, each counted once.

On $\ell^2(S_n)$ with uniform probability measure let
\[
 R_g f(\pi)=f(\pi g),\qquad L=I-\sum_g\mu(g)R_g,\qquad
 \HH=\operatorname{span}\{\one,\sgn\}^{\perp}.
\]
Both the constant and sign lines are invariant under every $R_g$, so $\HH$ is also invariant. Put $\red=\lambda_{\min}(L|_{\HH})$.

\begin{theorem}[Permutations moving at most three points]\label{th:mixed}
With the assumptions above,
\begin{equation}\label{eq:main}
               \g/600\ \le\ \red\ \le\ \g .
\end{equation}
If $q=0$, the gap on $A_n$ equals $\red$. If $q>0$, the ordinary gap on $S_n$ is $\min\{2q,\red\}$.
\end{theorem}

Indeed, $L\sgn=2q\,\sgn$. When $q=0$ the two parity classes carry equivalent copies of the walk on $A_n$, and $\HH$ removes the constants on both classes. The positive lower bound then also implies generation of $A_n$ in the even case and of $S_n$ when $q>0$. This proves Theorem~\ref{th:pure} once \eqref{eq:main} is established. For the upper bound, if $h$ is a mean-zero eigenfunction of $L_1$ for $\g$, then $f(\pi)=h(\pi^{-1}(1))$ is an eigenfunction of $L$ for $\g$. Each fibre of $\pi\mapsto\pi^{-1}(1)$ contains equally many even and odd permutations, so $f\in\HH$.

\paragraph{Strategy for the lower bound.}
Fix a unit vector $v\in\HH$. We shall choose disjoint transpositions depending on $v$ and approximate every edge transposition acting on $v$ by one of these at either endpoint. Their simultaneous eigenspaces carry signs. If both signs occur, the one-point Poincar\'e inequality detects their separation. For the two constant sign patterns we use the weighted transposition theorem, twisting one of the vectors by the sign character.

\section{Comparing transpositions along a matching}\label{sec:match}
Let $S_e=R_{(x\,y)}$ for $e=\{x,y\}$ and put
\[
 D(g)=\NN{(I-R_g)v},\qquad
 E=\ip{v}{Lv}=\frac12\sum_g\mu(g)D(g)^2,\qquad
 d_e=\min_{\substack{\mu(g)>0\\ e\subseteq\supp(g)}}D(g).
\]
Unitarity gives $D(g^{-1})=D(g)$ and $D(gh)\le D(g)+D(h)$. The contribution of a transposition to $\sum_e c_e d_e^2$ is at most its weight times its squared displacement. Each triple contributes at most three times half its weight times the squared displacement of either orientation. Consequently,
\begin{equation}\label{eq:B}
 B:=\sum_e c_e d_e^2\le 2E_{\rm tr}+3E_{\rm cyc}\le 3E,
\end{equation}
where $E_{\rm tr}$ and $E_{\rm cyc}$ denote the transposition and $3$-cycle parts of $E$.

\begin{lemma}\label{lem:near}
For distinct incident edges $e=\{x,y\}$ and $f=\{x,z\}$,
\begin{equation}\label{eq:near}
       \NN{(S_e-S_f)v}=D((x\,y\,z))\le 2(d_e+d_f).
\end{equation}
\end{lemma}
\begin{proof}
The product of the two transpositions is a $3$-cycle on $\{x,y,z\}$, giving the equality. Choose $a,b$ attaining the minima for $e,f$. If one support contains $x,y,z$, its cycle gives the bound directly. If the supports meet only at $x$, choose orientations so that $a(x)=y$ and $b(x)=z$. With products acting from right to left,
\[
                aba^{-1}b^{-1}=(x\,y\,z).
\]
This identity also holds if either or both of $a,b$ are transpositions. In the remaining case the two supports are $\{x,y,s\}$ and $\{x,z,s\}$ with a common fourth point $s$. Use
\[
                  (x\,s\,z)(x\,y\,s)=(x\,y\,z).
\]
Subadditivity gives the estimate in each case.
\end{proof}

For each vertex let $r_x=\min_{e\ni x}d_e$. Call an edge $e=\{x,y\}$ eligible if
\begin{equation}\label{eq:eligible}
                     d_e\le 2\min\{r_x,r_y\}.
\end{equation}
Fix any maximal matching $M$ among the eligible edges. It is nonempty because a globally minimizing edge is eligible.

\begin{lemma}\label{lem:matching}
One can assign an edge $m_x\in M$ to every vertex $x$, using its own matching edge when $x$ is matched, so that for all $e\ni x$,
\begin{equation}\label{eq:match}
 \NN{(S_e-S_{m_x})v}\le 2d_e+8r_x\le10d_e.
\end{equation}
\end{lemma}
\begin{proof}
At a matched vertex $x$, Lemma~\ref{lem:near} and eligibility give the stronger bound $2d_e+4r_x$, and the left side vanishes if $e=m_x$. Process the unmatched vertices in nondecreasing order of $r_x$. Choose $a=\{x,y\}$ with $d_a=r_x$. Then $r_y\le r_x$. If $y$ is unmatched, maximality implies that $a$ is ineligible, hence $2r_y<r_x$. Thus $m_y$ is already defined even when the list has ties. If $r_x=0$, the vertex $y$ must be matched.

Set $m_x=m_y$. By Lemma~\ref{lem:near}, the distance from $S_e v$ to $S_a v$ is at most $2d_e+2r_x$, also valid for $e=a$. The distance from $S_a v$ to $S_{m_y}v$ is at most $2r_x+4r_y$ when $y$ is matched, and at most $2r_x+8r_y$ by induction otherwise. Both bounds are at most $6r_x$. Adding the distances gives \eqref{eq:match}.
\end{proof}

\section{Joint signs and the lower bound}\label{sec:signs}
The operators $S_m$, $m\in M$, are commuting self-adjoint involutions. Their joint orthogonal projections are
\[
        P_\eta=\prod_{m\in M}\frac{I+\eta_mS_m}{2},
                 \qquad \eta\in\{-1,1\}^{M}.
\]
For $\sigma=\pm1$, let $v_\sigma$ be the projection of $v$ corresponding to the constant pattern $\eta_m=\sigma$. Write
\[
          b=1-\NN{v_+}^2-\NN{v_-}^2
            =\sum_{\eta\ {\rm nonconstant}}\NN{P_\eta v}^2.
\]

\begin{lemma}[Nonconstant signs]\label{lem:mixed}
We have $\g b\le100B$.
\end{lemma}
\begin{proof}
Set $U_x=S_{m_x}v$ and $\overline U=n^{-1}\sum_x U_x$. Fix a nonconstant $\eta$ and put $w=P_\eta v$. There are two matching edges with opposite signs. Their four distinct endpoints have projected values $P_\eta U_x$ equal to $w,w,-w,-w$. For any centre $z$ the contribution of these four values is
\[
       2\NN{w-z}^2+2\NN{-w-z}^2=4\NN{w}^2+4\NN{z}^2 .
\]
Taking $z=P_\eta\overline U$ and summing orthogonally gives
$4b\le\sum_x\NN{U_x-\overline U}^2$.
The one-point Poincar\'e inequality, applied coordinate by coordinate, gives
\begin{align*}
   4\g b
     &\le \g\sum_x\NN{U_x-\overline U}^2\\
     &\le \sum_{e=\{x,y\}}c_e\NN{U_x-U_y}^2
      \le 400 B.
\end{align*}
In the last inequality we compared both endpoint values with $S_e v$ using Lemma~\ref{lem:matching}.
\end{proof}

\begin{lemma}[Constant signs]\label{lem:const}
We have $\g(\NN{v_+}^2+\NN{v_-}^2)\le100B$.
\end{lemma}
\begin{proof}
Fix a positive edge $e=\{x,y\}$ and abbreviate $S=S_e$, $A=S_{m_x}$, $F=S_{m_y}$. Define
\[
   Q_\sigma=\frac{I+\sigma A}{2}\frac{I+\sigma F}{2},
   \qquad J_\sigma=\frac{I+\sigma S}{2}.
\]
Every matching edge that meets $e$ occurs in $Q_\sigma$, since a matched endpoint was assigned its own edge. When $A=F$ the repeated projection has the same effect as a single factor. Write $H_\sigma$ for the product of the projections on the remaining matching edges. They are disjoint from $e$, so $H_\sigma$ commutes with $S$, and $v_\sigma=H_\sigma Q_\sigma v$. Hence
\begin{align*}
  \NN{(I-\sigma S)v_\sigma}
    &=2\NN{H_\sigma(I-J_\sigma)(Q_\sigma-J_\sigma)v}\\
    &\le 2\NN{(Q_\sigma-J_\sigma)v}.
\end{align*}
The expansion $4(Q_\sigma-J_\sigma)=AF-I+\sigma(A+F-2S)$ and the identity $\NN{(AF-I)v}=\NN{(A-F)v}$ yield
\begin{align}
 \sum_{\sigma=\pm1}\NN{(I-\sigma S)v_\sigma}^2
 &\le \tfrac12\left(\NN{(A-F)v}^2+\NN{(A+F-2S)v}^2\right)\notag\\
 &=\NN{(A-S)v}^2+\NN{(F-S)v}^2
 \le 200 d_e^2. \label{eq:local}
\end{align}
The equality is the parallelogram identity and the last step uses \eqref{eq:match}.

The weighted interchange theorem \cite[Theorem~1.1]{CLR} for the conductances \eqref{eq:c} asserts that, for every mean-zero $u$ on $S_n$,
\begin{equation}\label{eq:aldous}
    \g\NN{u}^2\le\tfrac12\sum_e c_e\NN{(I-S_e)u}^2 .
\end{equation}
The rates $c_e$ need not sum to one. All the projections preserve $\HH$, so $v_+$ and $\sgn\cdot v_-$ both have mean zero. Multiplication by $\sgn$ is an isometry that anticommutes with each $S_e$. Apply \eqref{eq:aldous} to these two functions and add. Equation~\eqref{eq:local} bounds the result by $\tfrac12\sum_e c_e\,200 d_e^2=100B$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:mixed}]
Adding Lemmas~\ref{lem:mixed} and~\ref{lem:const} and using \eqref{eq:B} gives $\g\le200 B\le600 E$. The matching was allowed to depend on $v$, but the constant and the conductances are independent of $v$. Taking the infimum over all unit vectors in $\HH$ proves the lower bound.
\end{proof}

\section{Strict inequality on five points}\label{sec:five}
\begin{proposition}\label{prop:five}
Let $a=(1\,2\,3)$ and $b=(3\,4\,5)$. For the uniform measure on $\{a,a^{-1},b,b^{-1}\}$,
\[
             \g=\frac14,\qquad
             \gamma_{A_5}=\frac{3-\sqrt5}{4}.
\]
\end{proposition}
\begin{proof}
In any representation put $M=4I-a-a^{-1}-b-b^{-1}$. On the points this is the sum of the graph Laplacians of the two triangles. The differences $e_1-e_2$ and $e_4-e_5$ have eigenvalue $3$. On vectors constant on each of $\{1,2\},\{3\},\{4,5\}$, the eigenvalues are $0,1,5$, as one sees from the matrix
\[
            \begin{pmatrix}1&-1&0\\-2&4&-2\\0&-1&1\end{pmatrix}.
\]
This gives the first assertion.

Let $V$ be the zero-sum subspace of the point representation, $W$ the orthogonal complement of the point representation in the permutation module on unordered pairs, and $U=\bigwedge^2 V$. The embedding into the pair module sends $h$ to $\{i,j\}\mapsto h(i)+h(j)$ and is injective. The following table gives the characters, with both classes of $5$-cycles in the last column.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
 & $1$ & $(12)(34)$ & $(123)$ & $(12345)$\\
\midrule
$V$ & 4 & 0 & 1 & $-1$\\
$W$ & 5 & 1 & $-1$ & 0\\
$U$ & 6 & $-2$ & 0 & 1\\
\bottomrule
\end{tabular}
\end{center}
The rows follow by counting fixed points and fixed pairs, and by
$\chi_U(g)=(\chi_V(g)^2-\chi_V(g^2))/2$.
Thus the character of the regular representation is
$\one+4\chi_V+5\chi_W+3\chi_U$. By character theory it suffices to compute the spectra on these modules, after complexification.

Write $A=(I+a+a^{-1})/3$ and $B=(I+b+b^{-1})/3$. These are projections and $M=3(2I-A-B)$. On $W$ their common rank is $1$, and on $U$ it is $2$. The four products $a^{\pm1} b^{\pm1}$ are $5$-cycles. The table gives
\[
    \tr(AB)=\frac{\chi(1)+4\chi((123))+4\chi((12345))}{9},
\]
where $\chi$ is the character of the module in question. This is $1/9$ on $W$ and $10/9$ on $U$. On both modules $\tr M=24$ and $\tr(M^2)=128$, by expanding the square using $A^2=A$ and $B^2=B$.

On the common kernel of $A$ and $B$, the operator $M$ is $6I$. By the rank bounds this supplies at least three eigenvalues $6$ on $W$ and at least two on $U$. Removing three copies of $6$ on $W$ leaves two eigenvalues with sum $6$ and sum of squares $20$, hence $2,4$. On $U$ put
\[
       u_j=(e_1-e_j)\wedge(e_2-e_j)\quad (j=3,4,5),
       \qquad u=u_3,\quad w=u_4+u_5 .
\]
Substitution gives $Mu=2u-w$ and $Mw=-4u+4w$. This accounts for $3\pm\sqrt5$. After removing these and two copies of $6$, the remaining two eigenvalues have sum $6$ and sum of squares $28$. They are again $3\pm\sqrt5$. The least positive eigenvalue in the regular representation is therefore $3-\sqrt5$. Dividing by four proves the formula.
\end{proof}

\section{A family of double transpositions}\label{sec:four}
A single point can move between blocks rapidly even while the walk almost always respects a fixed partition into pairs. Parzanchevski and Puder illustrate a failure of one-point comparison using a long cycle and a transposition \cite[Example~4.2]{PP}. The following example uses only even involutions moving exactly four points.

\begin{theorem}\label{th:four}
For every $m\ge3$ there is a set of $m(m-1)+1$ double transpositions generating $A_{2m}$ whose uniform walk satisfies
\[
              \frac{\gamma_{A_{2m}}}{\g}
                 \le \frac{2m-1}{m^2(m-1)}.
\]
\end{theorem}
\begin{proof}
Partition the points into $B_i=\{a_i,b_i\}$, $1\le i\le m$. For each $i<j$ include
\[
       s_{ij}=(a_i\,a_j)(b_i\,b_j),\qquad
       f_{ij}=(a_i\,b_i)(a_j\,b_j).
\]
Include one further permutation $\tau=(a_1\,a_2)(a_3\,b_3)$. These $N=m(m-1)+1$ distinct permutations are involutions.

\paragraph{Generation.}
The product $\tau f_{13}=(a_1\,b_1\,a_2)$ and its conjugates by the subgroup generated by the $s_{ij}$ give every $(a_i\,b_i\,a_j)$ with $i\ne j$. The pairs covered by these triples form a connected graph. For completeness, if two incident pairs $xy,xz$ are each covered by a $3$-cycle in a subgroup, the identities in the proof of Lemma~\ref{lem:near} put $(x\,y\,z)$ in that subgroup. Thus the pair $yz$ is covered as well. Closing along paths gives the complete graph and then all $3$-cycles. These generate $A_{2m}$, and all the generators used here are even.

\paragraph{One point.}
Multiply $L_1$ by $N$ and omit the positive semidefinite summand $I-\tau$ in the point representation. Label a point by its block and its position in that block. The remaining operator is
\[
          L_{K_m}\otimes I_2+(m-1)I_m\otimes L_{K_2},
\]
where $L_{K_r}$ is the Laplacian of the complete graph with unit edge weights. Indeed the $s_{ij}$ interchange blocks and each block occurs in $m-1$ flips $f_{ij}$. The least positive eigenvalue of the displayed operator is $\min\{m,2(m-1)\}=m$, so $\g\ge m/N$.

\paragraph{Two points.}
For an unordered pair $C$ let $h(C)$ be the indicator that $C$ is one of the blocks $B_i$. Write $D=\binom{2m}{2}$ and $p=m/D=1/(2m-1)$. The alternating group acts transitively on unordered pairs. Thus
\[
             F(\pi)=h(\pi^{-1}B_1)-p
\]
has mean zero and squared norm $p(1-p)$ for uniform $\pi\in A_{2m}$. Every $s_{ij}$ and $f_{ij}$ preserves the partition. The permutation $\tau$ takes two blocks to nonblocks and takes two nonblocks to blocks. It follows that
\[
   \ip{F}{LF}=\frac{4}{2ND},\qquad
   \gamma_{A_{2m}}\le \frac{2}{NDp(1-p)}
        =\frac{2m-1}{m(m-1)N}.
\]
Dividing by the one-point lower bound proves the claim.
\end{proof}

Together with Theorem~\ref{th:pure}, this gives a sharp threshold in terms of the maximum support size for symmetric generating walks on alternating groups. The four-point obstruction uses double transpositions. The test function in the proof is already a function of an unordered pair, so the example leaves open comparison by actions on a bounded number of points. If $c_*$ denotes the best uniform lower constant in \eqref{eq:pure}, Theorem~\ref{th:pure} and Proposition~\ref{prop:five} give $1/600\le c_*\le 3-\sqrt5$.

\paragraph{Provenance.}
The author proposed investigating the placement of supports in spectral gap comparisons. OpenAI ChatGPT (including dot) and Codex were used to develop the arguments, draft the manuscript, check the literature and run finite tests in Python. AI systems generated most of the text and substantial parts of the proofs. The proofs are independent of the computations. No formal verification is claimed.

\end{document}